\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Frob}{Frob}

\setlist[enumerate]{topsep=5pt,itemsep=4pt}
\title[An unconditional Artin--Matthews theorem]{An Unconditional Artin--Matthews Theorem for Simultaneous Primitive Roots}
\author{Vlado Vojdanovski}
\date{}
\hypersetup{pdftitle={An Unconditional Artin--Matthews Theorem for Simultaneous Primitive Roots},
 pdfauthor={Vlado Vojdanovski}}
\begin{document}
\begin{abstract}
Let $S$ be a finite set of integers different from $0$ and $\pm1$.
We prove that the primes for which every member of $S$ is a primitive
root have positive lower relative density precisely when neither of
Matthews' two obstructions occurs. The proof uses the marked estimates
for prime predecessors and uniform splitting estimates of OpenAI.
Its principal step is a refinement of the large-prime-factor law for
prime predecessors by a fixed cubic Frobenius condition. We obtain this
refinement from a shifted bilinear estimate for cubic theta series, a
divisor-weighted positive sieve estimate, and a prime-extraction argument
that retains the natural Hecke coefficients. The resulting lower bound
holds in every sufficiently large dyadic interval.
\end{abstract}
\maketitle

\section{Introduction}

For a nonempty finite set
\[
 S=\{a_1,\ldots,a_r\}\subset\Z\setminus\{0,1,-1\},
\]
write $\mathcal P_S$ for the primes $p\nmid a_1\cdots a_r$ such that
\[
 \ord_p(a_i)=p-1\qquad(1\leq i\leq r).
\]
There are two elementary obstructions to the infinitude of this set:
\begin{enumerate}[label=\textup{(\Alph*)},ref=\Alph*]
\item\label{obs:A} The product of some odd-cardinality subset of $S$
 belongs to $\Q^{\times2}$.
\item\label{obs:B} The product of some even-cardinality subset of $S$
 belongs to $-3\Q^{\times2}$, and, for every prime $\ell\equiv1\pmod3$,
 at least one element of $S$ is a cube modulo $\ell$.
\end{enumerate}
Here a cube modulo a prime includes zero. The subsets in these conditions
consist of distinct elements of $S$.

\begin{theorem}\label{thm:main}
If neither \textup{(A)} nor \textup{(B)} holds, there are constants
$c_S>0$ and $x_S$ such that
\begin{equation}\label{eq:main}
 \#\{x<p\leq2x:p\in\mathcal P_S\}\geq c_S\frac{x}{\log x}
 \qquad(x\geq x_S).
\end{equation}
Consequently,
\[
 \liminf_{x\to\infty}
 \frac{\#(\mathcal P_S\cap[1,x])}{\pi(x)}>0.
\]
If either \textup{(A)} or \textup{(B)} holds, $\mathcal P_S$ is finite.
\end{theorem}

Matthews established this obstruction classification under the generalized
Riemann hypothesis~\cite{Matthews}. Anwar and Pappalardi proved its
infinitude direction under Schinzel's Hypothesis~H and gave an elementary
treatment of the finite obstructions~\cite{AnwarPappalardi}. For one
integer, Bhargava has proved positive lower relative density by combining
marked Type~II estimates with a uniform zero-free half-plane~\cite{Bhargava}.
The conclusion here is likewise a lower-density statement; the exact
conjectural density is not needed.

The simultaneous problem has an additional cubic feature. Requiring every
$a_i$ to be a quadratic nonresidue can force $p\equiv1\pmod3$. One must
then ensure that none of the $a_i$ is a cube modulo $p$. This condition is
encoded by Frobenius in
\[
 K=\Q(\zeta_3,a_1^{1/3},\ldots,a_r^{1/3}),
\]
and generally cannot be specified by rational congruences alone. We prove
a large-prime-factor law with this fixed Frobenius condition. Once it is
available, the remaining index obstructions are removed by uniform
splitting estimates and an elementary product argument.

\subsection{The analytic statement}
Fix $0<\eps<1/4$ and a nonzero function
$\Phi\in C_c^\infty((1,2))$ with $0\leq\Phi\leq1$. Put
\begin{equation}\label{eq:giant-def}
 I_x=(x^{1-\eps},x^{1-\eps/2}],\qquad
 f_x(u)=\sum_{\substack{\ell\in I_x\\\ell\ {\rm prime}}}\ind_{\ell\mid u},
 \qquad C_x=\sum_{\substack{\ell\in I_x\\\ell\ {\rm prime}}}\frac1\ell.
\end{equation}
On the support of $\Phi(u/x)$, the function $f_x$ takes only the values
zero and one for sufficiently large $x$. Mertens' theorem gives
\begin{equation}\label{eq:c-eps}
 C_x\longrightarrow c_\eps
 :=\log\frac{1-\eps/2}{1-\eps}>0.
\end{equation}
Let $F=\Q(\zeta_3)$ and $H=\Gal(K/F)$. Complex conjugation acts by
inversion on $H$. Thus an inversion-stable subset $\mathcal C\subset H$
defines an unambiguous Frobenius condition at unramified rational primes
that split in $F$.

\begin{theorem}\label{thm:reservoir}
Let $K=F(b_1^{1/3},\ldots,b_s^{1/3})$ for fixed nonzero rational numbers
$b_i$, and let $\mathcal C\subset H$ be inversion-stable. Let $3\mid M$,
and let $U\subset(\Z/M\Z)^\times$ consist of classes congruent to $1$
modulo $3$. Then
\begin{align}\label{eq:reservoir}
 &\sum_{\substack{p\ {\rm prime}\\p\ {\rm unramified\ in}\ K}}
 \Phi\!\left(\frac{p-1}{x}\right)
 \ind_{p\bmod M\in U}\ind_{\Frob_p\in\mathcal C}f_x(p-1)
 \notag\\
 &\hspace{25mm}=
 \left(\frac{|U|}{\varphi(M)}\frac{|\mathcal C|}{|H|}
 c_\eps\int_0^\infty\Phi(t)\,dt+o(1)\right)\frac{x}{\log x}.
\end{align}
Without a Frobenius condition, the same assertion holds for every fixed
$M$ and every $U\subset(\Z/M\Z)^\times$, with $|\mathcal C|/|H|$ omitted.
\end{theorem}

The proof has three analytic parts. First we extend the interior
prime-predecessor law to fixed arithmetic progressions. Next we prove
that the nontrivial cubic trace terms have zero mean in the statistic
\eqref{eq:giant-def}. This uses a weight-one extension of the shifted
bilinear estimate of Assing, Blomer, and Li~\cite{ABL}, followed by a
positive sieve bound with the divisor function as a majorant. Finally,
finite character expansion gives Theorem~\ref{thm:reservoir}.

\subsection{External inputs and notation}
We use the marked Type~II coefficient criterion of
\cite[Lemma~10.2]{AR}, the correlation and prime-extraction framework of
\cite[Sections~3--7]{PD}, and the block sieve of
\cite[Lemma~2.9]{S}. The precise forms used below are stated where they
enter the argument. The Hecke zero-free input is
\cite[Theorem~1.1 and Lemma~4.8]{QRH}: finite-order Hecke $L$-functions
over $F$ have no zeros in $\Re s>7/8$, with conductor-uniform polynomial
growth in a fixed strip. The splitting estimate used at the end is
\cite[Lemmas~9.1--9.2 and proof of Proposition~2.2]{AR}.

We write $e(t)=\exp(2\pi it)$, $L=\log x$, and $\tau(n)$ for the divisor
function. The functions $\omega(n)$ and $\Omega(n)$ count prime factors
without and with multiplicity, respectively, and $P^-(n)$ denotes the
least prime factor, with $P^-(1)=\infty$. All implied constants may depend
on the fixed field, characters, and smooth functions under discussion.
Each modulus and each finite family of auxiliary intervals is fixed
before $x$ tends to infinity. The order of the later auxiliary limits
will be specified explicitly.

\section{Divisor weights and the marked bilinear estimate}
\label{sec:preliminaries}

We use finite collections of small prime divisors to insert weights into
bilinear sums.  We give the definitions and the precise external estimate
needed below.  All numbers of bands and all band exponents in this section
are fixed before $x$ tends to infinity.

Put
\[
 L=\log x,\qquad w_x=\exp(L^{0.24}),\qquad
 V(y)=\prod_{p\leq y}\left(1-\frac1p\right).
\]
We write $P^-(n)$ for the least prime divisor of $n>1$, and put
$P^-(1)=\infty$.  A positive integer $n$ is $y$-rough if $P^-(n)>y$.
Dirichlet characters, including principal characters, are extended by
zero on integers not coprime to their modulus.

\subsection{The divisor weights}

Fix $K\geq1$ and
$0.1<\alpha_1<\cdots<\alpha_K<0.2$.  Set
\[
 \mathcal P_i=\{p\text{ prime}:\exp(L^{\alpha_i})\leq p\leq
                 \exp(2L^{\alpha_i})\},\qquad
 V_i=\sum_{p\in\mathcal P_i}\frac1p,
 \qquad
 \omega_i(u)=\sum_{p\in\mathcal P_i}\mathbf1_{p\mid u}.
\]
The bands $\mathcal P_i$ are disjoint for large $x$, and
$V_i=\log2+o(1)$.  With $\rho=1/2$, define
\begin{equation}\label{eq:array-weight}
 W(u)=\prod_{i=1}^K
       \frac{\omega_i(u)\rho^{\omega_i(u)-1}}{V_i}.
\end{equation}
The factor is zero when $\omega_i(u)=0$.  We call the collection of
bands, together with this weight, an \emph{array}.  The weight is
nonnegative, supported on integers having a prime divisor in every
band, and bounded by a constant depending only on $K$ for large $x$.
Equivalently, with $\omega_{\rm band}(u)=\sum_i\omega_i(u)$,
\[
 W(u)=\rho^{\omega_{\rm band}(u)-K}
 \sum_{\substack{p_i\in\mathcal P_i\ (1\leq i\leq K)\\
                  p_1\cdots p_K\mid u}}
       \prod_{i=1}^K V_i^{-1}.
\]
This identity specifies the normalization when one prime divisor is
selected from each band.  In particular, the sum over selected divisors
is a counting sum; the reciprocal factors $1/p_i$ enter its mean.

The \emph{independent divisor model} replaces the indicators
$\mathbf1_{p\mid u}$, for all primes in the arrays under consideration,
by independent Bernoulli variables of means $1/p$.  Denote its
expectation by $\mathbb E_x$, and put
\begin{equation}\label{eq:array-mean}
 m_W=\mathbb E_x W.
\end{equation}
For example, independence between bands gives the exact formula
\[
 m_W=\prod_{i=1}^K
 \left\{
 \prod_{p\in\mathcal P_i}\left(1-\frac{1-\rho}{p}\right)
 \frac1{V_i}\sum_{p\in\mathcal P_i}\frac1{p-(1-\rho)}
 \right\}.
\]
Consequently, for constants depending on $K$ but not on the fixed band
exponents,
\begin{equation}\label{eq:array-moments}
 0<c_K\leq m_W\leq C_K,
 \qquad \mathbb E_x(W^2)\leq C_K
\end{equation}
for all sufficiently large $x$.  The upper bounds also follow directly
from boundedness of $W$.  For the lower bound, the event of exactly one
divisor in each band has probability bounded below, since
$V_i\longrightarrow\log2$ and
$\sum_{p\in\mathcal P_i}p^{-2}\longrightarrow0$.

Let
\[
 u_{\mathcal P}=\prod_{p\in\bigcup_i\mathcal P_i}p^{v_p(u)}.
\]
A function $F:\N\to\C$ is \emph{invariant under the band primes} if
\begin{equation}\label{eq:band-invariance}
 F(pu)=F(u)\quad
 (u\geq1,\ p\in\bigcup_i\mathcal P_i).
\end{equation}
Equivalently, $F(u)$ depends only on $u/u_{\mathcal P}$.  This condition
removes the whole band-prime part, including repeated prime factors.
The centered large-prime statistic $f_x-C_x$ is invariant in this sense
for sufficiently large $x$.

\subsection{The coefficient criterion}

The following is the coefficient criterion of
\cite[Lemma~10.2]{AR}.  Its important uniformity is that the required
number $K$ of bands is independent of their particular fixed exponents.

\begin{proposition}[Marked bilinear estimate]\label{prop:transfer}
Fix $\delta,C,D>0$.  Suppose that $H_m,H_n\geq x^\delta$ and
$X=H_mH_n\asymp x$, with fixed comparison constants.  Let $F$ satisfy
$|F|\leq1$ and \eqref{eq:band-invariance}.  Let $\alpha_m,\beta_n$ be
supported on $w_x$-rough integers in $[H_m,2H_m]$ and $[H_n,2H_n]$,
respectively, with $|\alpha_m|,|\beta_n|\leq L^C$.  The support of
$\alpha$ may be restricted to any interval $I\subseteq[H_m,2H_m]$.
Assume that, for every fixed $A_0,B,A>0$, every Dirichlet character
$\vartheta$ modulo $k\leq L^{A_0}$, and every $|t|\leq2XL^B$,
\begin{equation}\label{eq:coefficient-test}
 \frac1{H_m}\left|\sum_m\alpha_m\vartheta(m)m^{it}\right|
       \ll_A L^{-A},
\end{equation}
uniformly in the interval, character, and frequency.  Constants in this
hypothesis may depend on all fixed parameters defining the coefficient.
Then, for sufficiently large fixed $K$,
\begin{equation}\label{eq:marked-bilinear}
 \left|\sum_{m,n}\alpha_m\beta_n F(mn-1)W(mn-1)\right|
       \ll X L^{-D}.
\end{equation}
The required lower bound on $K$ is independent of the band exponents
$\alpha_i$.  The implicit constant and the threshold for $x$ may depend on
those exponents and on all other fixed data.
\end{proposition}

The version with prime-minus-rough coefficients is
\cite[Theorem~3.1]{PD}.  In particular, the sequence
\begin{equation}\label{eq:prime-rough-coefficient}
 \alpha_m=m^{iv}
 \left(\mathbf1_{m\text{ prime}}
       -\frac{\mathbf1_{P^-(m)>w_x}}{V(w_x)\log m}\right),
 \qquad |v|\leq L^C,
\end{equation}
restricted to a permitted interval, satisfies
\eqref{eq:coefficient-test} by \cite[Lemma~5.2]{PD}.
Multiplying this coefficient by a fixed Dirichlet character preserves
the criterion: the product with a test character has modulus at most
$M L^{A_0}\leq L^{A_0+1}$ for all sufficiently large $x$, where $M$ is
fixed.  This observation will be used for fixed arithmetic progressions.

\subsection{Removing the divisor weights at primes}

We also record the positive estimate that will remove these weights.
Choose $b$ arrays $W_1,\ldots,W_b$, each with $K$ bands, so that all
their band exponents are distinct.  Write $m_j=\mathbb E_xW_j$ and
\[
 Z_b(u)=\left(\frac1b\sum_{j=1}^b\frac{W_j(u)}{m_j}-1\right)^2.
\]
Disjoint arrays are independent in the divisor model.  Thus
\begin{equation}\label{eq:model-array-variance}
 \mathbb E_x Z_b
 =\frac1{b^2}\sum_{j=1}^b
       \operatorname{Var}_x(W_j/m_j)
 \leq \frac{C_K}{b}.
\end{equation}
For every fixed nonnegative smooth compactly supported $\Phi$ on
$(0,\infty)$, the prime version is
\begin{equation}\label{eq:array-variance}
 \limsup_{x\to\infty}\frac{L}{x}
 \sum_{p\text{ prime}}\Phi((p-1)/x)Z_b(p-1)
       \ll_\Phi\frac{C_K}{b}.
\end{equation}
The constant is independent of $b$ and of the fixed band exponents.
Here and below $b$ is fixed while taking the limit in $x$.

For completeness, this estimate uses only the progression calculation
and the positive sieve in \cite[\S7]{PD}.  The summed progression
estimate of \cite[Lemma~7.2]{PD}, with the large-prime statistic omitted,
applies to $Z_b$: its expansion contains constants, single arrays, and
products of two arrays, including repeated arrays.  Apply the upper
bound in the block sieve of \cite[Lemma~2.6]{PD} at depth $2$, with
$z=x^{c_0/20}$ for a fixed permitted progression exponent $c_0>0$.
Its divisor level is $z^{10}=x^{c_0/2}$, inside that progression
range.  Every prime $p$ in the support exceeds $z$, so its contribution
is bounded by the sifted nonnegative weight.  The main term is
$O_\Phi(x\mathbb E_xZ_b/\log z)$, and the summed remainder is
$o(x/L)$.  Equation~\eqref{eq:model-array-variance} proves
\eqref{eq:array-variance}.

In particular, if $|a_p|\leq C$ at primes, Cauchy's inequality and the
prime number theorem give
\begin{equation}\label{eq:array-removal}
 \limsup_{x\to\infty}\frac Lx
 \left|\sum_p\Phi((p-1)/x)a_p
       \left(\frac1b\sum_{j=1}^b\frac{W_j(p-1)}{m_j}-1\right)\right|
       \ll_{\Phi,C}\sqrt{\frac{C_K}{b}}.
\end{equation}
This estimate concerns bounded prime coefficients; it requires no
bound for their extension to composite integers.

\section{A giant prime factor in a fixed progression}
\label{sec:progressions}

The distribution of a large prime factor of $p-1$ will be needed with
$p$ restricted to a fixed residue class.  We prove this extension here.
The modulus remains fixed throughout the argument.

\begin{proposition}\label{prop:progressions}
Let $M\geq1$, let $U\subset(\Z/M\Z)^\times$, and put
\[
 B_U(n)=\mathbf1_{n\bmod M\in U},\qquad d_U=\frac{|U|}{\varphi(M)}.
\]
For the giant-factor statistic $f_x$ and reciprocal sum $C_x$ defined
above, and any fixed smooth function $\Phi$ of compact support in
$(0,\infty)$, one has
\begin{equation}\label{eq:ap-centered}
 \sum_{p\ {\rm prime}}\Phi\left(\frac{p-1}{x}\right)B_U(p)
       \bigl(f_x(p-1)-C_x\bigr)=o\left(\frac{x}{\log x}\right).
\end{equation}
Consequently,
\begin{equation}\label{eq:ap-giant}
 \sum_{p\ {\rm prime}}\Phi\left(\frac{p-1}{x}\right)B_U(p)f_x(p-1)
 =\left(d_Uc_\eps\int_0^\infty\Phi(t)\,dt+o(1)\right)
       \frac{x}{\log x}.
\end{equation}
All constants may depend on $M,U,\eps$, and $\Phi$.
\end{proposition}

The proof extends the prime extraction in \cite[Section~7]{PD}.
There are three points to check: the one-sided replacement of a prime
factor, the two-sided correlation after the small prime factors have
been removed, and the positive sieve used to remove the auxiliary
weights.  We give these checks explicitly.

\subsection{Character twists in the replacement estimates}
Retain the roughness threshold $w_x$ and the sieve product $V$ from
Section~\ref{sec:preliminaries}.
For a fixed Dirichlet character $\chi$ modulo $M$, the replacement
coefficient is
\begin{equation}\label{eq:ap-replacement-coefficient}
 \alpha_\chi(m)=\chi(m)m^{iv}
 \left(\mathbf1_{m\ {\rm prime}}-
       \frac{\mathbf1_{P^-(m)>w_x}}{V(w_x)\log m}\right),
\end{equation}
restricted to the interval occurring in the replacement.  Dirichlet
characters are extended by zero on nonunits.

The marked coefficient estimate \cite[Lemma~10.2]{AR} applies to
\eqref{eq:ap-replacement-coefficient}.  Indeed, testing this coefficient
against a character $\theta$ of modulus at most $L^A$ gives the original
prime-minus-rough coefficient tested against $\chi\theta$.  The latter
has a modulus at most $M L^A$, and hence at most $L^{A+1}$ for sufficiently
large $x$.  The long-coefficient estimate \cite[Lemma~5.2]{PD}, with this
larger fixed exponent, supplies every required logarithmic saving,
uniformly in the interval and the prescribed frequency range.  This
also applies to the conjugate coefficient.  Rough support and size
bounds are unchanged.  In particular, the second coefficient may be
multiplied by $\chi(n)$ as well.  The number of marking bands can be
chosen independently of their particular admissible exponents.

The corresponding two-sided assertion requires a separate argument:
a character of an integer need not be unchanged when an active prime
factor is removed.  We recall the notation needed for that argument.
Let $\mathcal P_g$ be the disjoint active prime groups in
\cite[Section~6]{PD}, let
\[
 V_g=\sum_{q\in\mathcal P_g}\frac1q,
 \qquad \omega_g(n)=\sum_{q\in\mathcal P_g}\mathbf1_{q\mid n},
 \qquad \omega_{\mathcal P}(n)=\sum_g\omega_g(n),
\]
and let $n_*$ be obtained from $n$ by removing all powers of primes in
$\mathcal P=\bigcup_g\mathcal P_g$.  There are $O(\log L)$ groups, each
with reciprocal mass bounded above and below by fixed positive
constants; the small groups lie between $\exp(L^{0.27})$ and
$\exp(L^{0.36})$, and the large groups between $\exp(L^{0.39})$ and
$\exp(L^{0.46})$.  For their fixed damping parameter $0<q_0<1$, put
\[
 A_{\mathbf t}(n)=q_0^{\omega_{\mathcal P}(n)-\sum_g t_g}
       \prod_g\frac{(\omega_g(n))_{t_g}}{V_g^{t_g}},
 \qquad A_1=A_{(1,\ldots,1)},
\]
where $(u)_t=u(u-1)\cdots(u-t+1)$, and the weight is zero if some
$\omega_g(n)<t_g$.  Bounded tests on the represented prime lists are
allowed in these weights.  For bounded $t_g$ they have size $L^{O(1)}$.
The fixed marking array $W$ uses smaller primes and is disjoint from
these groups.  Define
\[
 F_x(w)=W(w)\bigl(f_x(w)-C_x\bigr).
\]
Both $W$ and $f_x$ are invariant under multiplication by any active
prime, including its higher powers.  The same is therefore true of
$F_x$.

\begin{lemma}\label{lem:ap-two-sided}
Let $G(n)=G(n_*)$ and suppose
$|G(n)|\leq L^C\tau(n_*)^C$ for a fixed $C$.
For every fixed smooth compactly supported $\Psi$ and every $A>0$,
\begin{equation}\label{eq:ap-two-sided}
 \sum_{w\geq1}\frac{\Psi(w/x)}w F_x(w)\chi(w+1)G(w+1)
                 A_1(w)A_1(w+1)\ll L^{-A}.
\end{equation}
\end{lemma}

\begin{proof}
We modify the graph proof of \cite[Theorem~6.1]{PD}.  In its physical
coordinates an edge joins $n$ to $n'=n+D$, where $D=D_RD_C$ is the
product of its prime labels.  The factor $D_R$ consists of labels shared
by the two endpoints; $D_C$ consists of the remaining labels.  For large
$x$, every label is prime to $M$.

Use $\chi(n')G(n')$ at the second endpoint and multiply the edge by
$\overline{\chi(D)}$.  This modification is allowed by the graph
transference estimate \cite[Proposition~6.2]{PD}.  To see this, write
$e(t)=\exp(2\pi it)$ and expand
\[
 \overline{\chi(D)}=\sum_{r\bmod M}c_r e(rD/M),\qquad
 c_r=\frac1M\sum_{a\bmod M}\overline{\chi(a)}e(-ra/M).
\]
Parseval and Cauchy's inequality give $\sum_r|c_r|\leq\sqrt M$.
Since
\[
 e(rD/M)=e(rn'/M)e(-rn/M),
\]
each summand is the original graph pairing with both endpoint vectors
multiplied by $e(rn/M)$, using conjugation at the first endpoint in the
inner product.  These phases preserve all norms, supports, and
independence from the sampled prime labels.  The factor $\chi(n')$
can only decrease absolute values.  Thus the same transference bound
and the same finite family of comparison patterns
\cite[Proposition~6.3]{PD} apply.  Separating the smooth factor by Mellin
inversion commutes with this finite Fourier expansion.

Recombine the Fourier sum before removing the shared labels.  On
writing $n=D_Rw$ and $n'=D_R(w+D_C)$, the character factors become
\begin{equation}\label{eq:ap-shared-labels}
 \overline{\chi(D_RD_C)}\chi(D_R(w+D_C))
       =\overline{\chi(D_C)}\chi(w+D_C).
\end{equation}
This identity includes nonunits $w+D_C$, when both sides vanish.
The invariant cores can now be stripped exactly as in the original
proof.  Their reciprocal prime factors and damping weights are
unchanged; all collision errors have the original positive bounds.
The pattern with $D_C=1$ is precisely \eqref{eq:ap-two-sided}.

For a comparison pattern, $D_C=D_AD_B$, with the two free prime
products sampled independently.  Its separated expression has the
form
\[
 \mathbb E\, b_1(D_A)b_2(D_B)
       \sum_w\mathcal U(w)\mathcal V(w+D_AD_B),
 \qquad |b_1|,|b_2|\leq1.
\]
Here $\mathcal U$ and $\mathcal V$ are the first and second endpoint
sequences, including their smooth cutoffs and marked weights; the
expectation uses the reciprocal-prime measures of the two free lists.
Equation \eqref{eq:ap-shared-labels} replaces these three factors by
\[
 b_1(D_A)\overline{\chi(D_A)},\qquad
 b_2(D_B)\overline{\chi(D_B)},\qquad
 \chi(y)\mathcal V(y),
\]
respectively, and leaves $\mathcal U$ unchanged.  The comparison
estimates in \cite[Section~6]{PD} allow arbitrary bounded free-list
tests.  They use the second endpoint only through its global square
norm and coefficient mean-square bounds, which are preserved here.
Their local Fourier-energy and divisor-model cancellation estimates
act on the unchanged first endpoint.  Hence each comparison retains
its arbitrary logarithmic saving.  Subtracting the comparison terms
from the graph estimate proves the lemma.
\end{proof}

\subsection{The positive sieve in residue classes}
We may assume $\Phi\geq0$, by decomposing a general smooth function into
finitely many such functions with scalar coefficients.  Let $H$ be a
fixed marking-array weight, a product of two such weights, or a fixed
linear combination of these, and write $\mathbb E_x(H)$ for its
independent-divisor-model mean.  Choose $0<c_0<\eps/4$.
The progression estimate \cite[Lemma~7.2]{PD} has the following version:
\begin{align}
 \sum_{r\leq x^{c_0}}\Bigg|&
 \sum_{\substack{u\geq1\\r\mid u+1}}
       \Phi(u/x)B_U(u+1)f_x(u)H(u) \notag\\[-2mm]
 &-\frac{|U|}{M}\frac{\mathbf1_{(r,M)=1}}r\,
       xC_x\mathbb E_x(H)\int_0^\infty\Phi(t)\,dt
                   \Bigg|\ll_A xL^{-A}.
 \label{eq:ap-progression-estimate}
\end{align}
The same formula holds with $f_x$ and $C_x$ replaced by $1$.

Here is the modification of its proof.  Expand $H$ by the
represented-divisor expansion used in that lemma, keeping its positive
Bonferroni remainder.  Each retained divisor $d'$ is composed of
marking primes and has size $x^{o(1)}$; its total coefficient mass is
$x^{o(1)}$.  For a giant prime $\ell$ write $u=\ell y$.
Both $\ell$ and $d'$ are prime to the fixed $M$ for large $x$.
If $(r,M)>1$, no term is possible.  If $(r,M)=1$, the congruences for
a given $a\in U$ are
\[
 \ell y\equiv-1\pmod r,\qquad
 \ell y\equiv a-1\pmod M,\qquad d'\mid y.
\]
When $(d',r)=1$, smooth counting in the resulting progression gives
\[
 \frac{x}{Mr\ell d'}\int_0^\infty\Phi(t)\,dt+O_\Phi(1);
\]
otherwise there is no solution.  There is no need for $a-1$ to be a
unit modulo $M$.  The total rounding error is
$x^{1-\eps/2+c_0+o(1)}$, and the positive remainder and the exclusion of
marking primes dividing $r$ have the bounds of
\cite[Lemma~7.2]{PD}.  This proves
\eqref{eq:ap-progression-estimate} with the same model mean.

The local density of the condition $q\mid u+1$ in this calculation is
\[
 g(q)=\begin{cases}0,&q\mid M,\\1/q,&q\nmid M.\end{cases}
\]
For $z$ larger than the prime divisors of $M$,
\begin{equation}\label{eq:ap-sieve-density}
 \prod_{q\leq z}(1-g(q))=\frac{M}{\varphi(M)}V(z).
\end{equation}
The initial density $|U|/M$ therefore becomes $d_U$ at prime scale.
Apply the positive block sieve \cite[Lemma~2.6]{PD}, equivalently the
block construction of \cite[Lemma~2.9]{S}, with fixed even $h$ and
\[
 \gamma=\frac{c_0}{4h+3},\qquad z=x^\gamma.
\]
Its divisor level is at most $z^{4h+2}<x^{c_0}$, as required by
\eqref{eq:ap-progression-estimate}.  Subtracting $C_x$ times the
formula without $f_x$ cancels the main terms.  For a fixed nonnegative
array $W$, of mean $m_W$, this gives
\begin{equation}\label{eq:ap-presieve}
 \limsup_{x\to\infty}\frac{L}{xm_W}
 \left|\sum_{\substack{n\geq1\\P^-(n)>x^\gamma}}
 \Phi\left(\frac{n-1}{x}\right)B_U(n)W(n-1)
       \bigl(f_x(n-1)-C_x\bigr)\right|
       \ll \frac{e^{-h}}\gamma.
\end{equation}
The surviving constant may depend on the fixed progression and cutoff,
but not on the number or positions of the fixed marking bands.  The
factor $m_W$ occurs in both sieve main terms.  Errors depending on the
particular array disappear in the $x$-limit.

\subsection{Prime extraction and removal of the arrays}
Expand the residue-class indicator as
\begin{equation}\label{eq:ap-character-expansion}
 B_U(v)=\sum_{\chi\bmod M}b_\chi\chi(v),\qquad
 b_\chi=\frac1{\varphi(M)}\sum_{a\in U}\overline{\chi(a)}.
\end{equation}
The identity holds on nonunits as well.  In the composite removal of
\cite[Section~7]{PD}, a rough $v\asymp x$ is written as a product of a
bounded number of prime factors, the bound depending on $\gamma$.
Telescope each character term using
\eqref{eq:ap-replacement-coefficient}.  The other factors carry the
corresponding multiplicative character values.  All one-sided
replacement errors have arbitrary logarithmic saving, while the
predecessor core remains $f_x(v-1)-C_x$, clipped outside the required
range if necessary.  This clipping preserves its invariance under
marking primes.

In the subsequent allocation of active prime factors, retain
$\chi(v)$ as a factor of the whole integer $v$.  It is the same for
every allocation of a fixed factorization.  Thus the exact allocation
counts and damping identities are unchanged.  The errors in replacing
thresholds and logarithms by their stripped versions are bounded by the
same positive expressions as before, since $|\chi(v)|\leq1$; the
positive estimates controlling unsuccessful allocations are likewise
unchanged.  The remaining invariant core $G(v_*)$ is therefore the
original one.  Every final two-sided correlation is
\eqref{eq:ap-two-sided}.  Lemma~\ref{lem:ap-two-sided} bounds these
correlations with enough logarithmic saving to absorb the polynomial
in $L$ cost of the finite expansions.  Each composite contribution is
$o(x/L)$.  Consequently \eqref{eq:ap-presieve} also holds with its
rough sum replaced by the sum over primes.

For completeness, the last removal of the fixed arrays uses a positive
estimate.  Choose $b$ disjoint arrays $W_1,\ldots,W_b$, each with the
sufficient fixed number $K$ of bands, and let $m_j$ be their model means.
Put
\[
 Z_b(u)=\left|\frac1b\sum_{j=1}^b\frac{W_j(u)}{m_j}-1\right|^2.
\]
Apply \eqref{eq:ap-progression-estimate} without the giant factor to the
expansion of this nonnegative square, followed by the upper sieve.
The independent model for disjoint arrays, as in the deweighting step
of \cite[Section~7]{PD}, gives
\[
 \limsup_{x\to\infty}\frac{L}{x}
 \sum_{p\ {\rm prime}}\Phi\left(\frac{p-1}{x}\right)B_U(p)Z_b(p-1)
       \ll\frac{C_K}{b}.
\]
Cauchy's inequality, the boundedness of $f_x-C_x$ on the support, and
the prime-count upper bound now give
\[
 \limsup_{x\to\infty}\frac{L}{x}
 \left|\sum_{p\ {\rm prime}}\Phi\left(\frac{p-1}{x}\right)B_U(p)
                    \bigl(f_x(p-1)-C_x\bigr)\right|
       \ll \frac{e^{-h}}\gamma+\sqrt{\frac{C_K}{b}}.
\]
First fix $h,\gamma,K,b$ and the arrays, and take $x\to\infty$.
Next let $b\to\infty$ with $h,K$ fixed.  Finally let the even integer
$h\to\infty$, choosing a sufficient $K$ each time.  Since
$\gamma^{-1}=(4h+3)/c_0$, both errors vanish.  This proves
\eqref{eq:ap-centered}.  The prime number theorem in the fixed residue
classes, together with $C_x\to c_\eps$, proves
\eqref{eq:ap-giant} and completes the proof of
Proposition~\ref{prop:progressions}.

\section{Cubic Hecke characters and the prime coefficient estimate}
\label{sec:hecke}

Let $\eta$ be a nontrivial cubic Hecke character of $F=\Q(\zeta_3)$
satisfying $\eta^\sigma=\eta^{-1}$, where $\sigma$ is complex
conjugation. Extend $\eta$ by zero on ideals not coprime to its conductor,
and define
\begin{equation}\label{eq:hecke-coeff}
 L_F(s,\eta)=\sum_{n\geq1}\frac{\lambda_\eta(n)}{n^s},\qquad
 \lambda_\eta(n)=\sum_{\Nm\mathfrak a=n}\eta(\mathfrak a).
\end{equation}
The classical theta-series construction~\cite[\S4.8]{Miyake} associates to this series a
holomorphic cuspidal newform of weight one. Its nebentypus is
$\psi=\chi_{-3}$. Indeed, the restriction of $\eta$ to rational ideles
is both invariant under conjugation and equal to its inverse, and has
order dividing three; it is therefore trivial. Cuspidality follows from
$\eta\ne\eta^\sigma$. The induced representation is self-dual, so its
coefficients are real, including at ramified primes.

The ideal formula, or the degree-two Euler factors, gives
\begin{equation}\label{eq:hecke-bounds}
 |\lambda_\eta(n)|\leq\tau(n),\qquad
 \lambda_\eta(mn)=\lambda_\eta(m)\lambda_\eta(n)\quad((m,n)=1).
\end{equation}
At an unramified prime set
\[
 t_\eta(p)=
 \begin{cases}
 \eta(\mathfrak p)+\eta(\overline{\mathfrak p}),&p=\mathfrak p\overline{\mathfrak p}
       \text{ in }F,\\
 0,&p\text{ inert in }F.
 \end{cases}
\]
At the finitely many ramified primes put $t_\eta(p)=\lambda_\eta(p)$.
Thus $\lambda_\eta(p)=t_\eta(p)$ and $|t_\eta(p)|\leq2$ at every prime.
At an inert prime the Euler factor is $(1-p^{-2s})^{-1}$.
At a split prime with trace $2$, the coefficients at $p^j$ are $j+1$;
with trace $-1$ they are $1,-1,0,1,-1,0,\ldots$. These formulas
will allow us to keep the prime-power coefficients until their
contribution has been estimated.

\begin{lemma}\label{lem:prime-tests}
Fix $A_0,B,A,\delta,C>0$. Uniformly for Dirichlet characters $\theta$
of modulus $k\leq L^{A_0}$, intervals $J\subset[H,2H]$ with
$x^\delta\leq H\leq x^C$, and $|t|\leq x^B$, one has
\begin{equation}\label{eq:prime-tests}
 \frac1H\left|\sum_{p\in J}t_\eta(p)\theta(p)p^{it}\right|
 \ll_{\eta,A_0,B,A,\delta,C}L^{-A}.
\end{equation}
The same holds after inserting any fixed Dirichlet character.
\end{lemma}

\begin{proof}
Put $\xi=\eta(\theta\circ\Nm_{F/\Q})$. The norm pullback is
invariant under $\sigma$. If $\xi$ were principal, $\eta$ would be
invariant as well, contrary to $\eta^\sigma=\eta^{-1}\ne\eta$.
The primitive character inducing $\xi$ is thus nonprincipal and has
conductor norm $Q_\xi\ll_\eta k^2$.

The zero-free and strip-growth theorems in~\cite{QRH} imply
\begin{equation}\label{eq:log-derivative}
 \left|\frac{L_F'}{L_F}(15/16+iT,\xi)\right|
 \ll_\eta\log\bigl(Q_\xi(3+|T|)\bigr).
\end{equation}
Here is the uniformity argument. The disk centered at $2+iT$ with
radius $35/32$ lies in $\Re s>7/8$. Choose an analytic logarithm of
$L_F(s,\xi)$ on the disk, normalized by the Euler series at its center.
The strip-growth bound controls the real part of this logarithm by
$O(\log(Q_\xi(3+|T|)))$, while the value at the center is bounded.
The Borel--Carath\'eodory theorem, followed by Cauchy's estimate on two
slightly smaller disks, gives~\eqref{eq:log-derivative}, since the point
$15/16+iT$ is at distance $34/32$ from the center. The omitted Euler
factors of an imprimitive character contribute $O(\log(2k))$ there.

For a smooth function $g$ supported in a fixed positive dyadic interval,
Mellin inversion of $-L_F'/L_F$, with the oscillation carried in its
height variable, gives
\begin{align}\label{eq:smoothed-prime-ideal}
 &\sum_{\mathfrak p}\sum_{j\geq1}
 \xi(\mathfrak p)^j\log\Nm\mathfrak p\,
 g\!\left(\frac{(\Nm\mathfrak p)^j}{H}\right)
 (\Nm\mathfrak p)^{ijt}
 \notag\\[-2mm]
 &\hspace{30mm}\ll_g H^{15/16}\log\bigl(Q_\xi(3+|t|)\bigr).
\end{align}
We shifted the line of integration to $15/16$; nonprincipality and
zero-freeness ensure that no pole is crossed. The terms with residue
degree or exponent at least two contribute
$O(H^{1/2}(\log H)^2)$. The remaining terms are precisely the rational
prime sum with coefficient $t_\eta(p)\theta(p)\log p$, apart from
finitely many ramified primes.

To pass to an arbitrary interval $J$, smooth its endpoints in intervals
of length $HL^{-D}$. The derivative and Mellin norms increase by fixed
powers of $L$, and the boundary error is at most
$O(HL^{-D}\log H+\log H)$ by counting integers. Choose $D$ after $A$.
Since $H\geq x^\delta$, the factor $H^{-1/16}$ absorbs every such
logarithmic loss. Partial summation removes $\log p$ and proves the
claim. A fixed extra character only changes the conductor by a fixed
factor and hence is covered by increasing $A_0$.
\end{proof}

Combining Lemma~\ref{lem:prime-tests} with
Proposition~\ref{prop:transfer} applies the marked Type~II estimate
to the prime-supported coefficient
\[
 \alpha_m=\ind_{m\ {\rm prime}}\lambda_\eta(m)\chi(m)m^{iv},
 \qquad |v|\leq L^C,
\]
with zero comparison term. In particular, for every prescribed
logarithmic saving and sufficiently many fixed marking intervals,
\begin{equation}\label{eq:trace-type-ii}
 \sum_{m,n}\alpha_m\beta_nG(mn-1)W(mn-1)\ll xL^{-A}
\end{equation}
in the ranges of that proposition. The second coefficient may be any
allowed rough sequence of logarithmic size. The function $G$ is
invariant under multiplication by marking primes; the trace is placed
in $\alpha$, where Lemma~\ref{lem:prime-tests} supplies its cancellation.

\section{A shifted bilinear estimate at weight one}\label{sec:spectral}

Let $\varphi=\theta_\eta$ be the weight-one theta series attached to the
cubic character $\eta$ over $F=\Q(\zeta_3)$.  Its level $N$ is fixed,
its nebentypus is the quadratic character $\psi=\chi_{-3}$, and its
Fourier expansion is
\[
 \varphi(z)=\sum_{n\geq1}\lambda_\eta(n)e(nz),
 \qquad e(t)=\exp(2\pi i t).
\]
The coefficients are real and satisfy
$|\lambda_\eta(n)|\leq\tau(n)$.  This section proves the estimate needed
when a large prime factor is separated from its small cofactor.

\begin{proposition}\label{prop:bilinear}
Let $\Phi\in C_c^\infty((0,\infty))$ be fixed, let $X\geq2$, and let
$1\leq M_1\leq M_2$.  Suppose that $|\alpha_m|,|\beta_n|\leq1$ and that
$\alpha_m$ is supported on squarefree positive integers.  For every
$\nu>0$,
\begin{equation}\label{eq:bilinear}
 \left|\sum_{M_1\leq m\leq M_2}\sum_{n\geq1}
 \alpha_m\beta_n\Phi(mn/X)\lambda_\eta(mn+1)\right|
 \ll_{\eta,\Phi,\nu}
 X^\nu\left(XM_1^{-1/2}+X^{7/8}M_2^{3/8}\right).
\end{equation}
There is no coprimality restriction on $m$ and no further restriction
on $\beta_n$.
\end{proposition}

We adapt the argument of Assing--Blomer--Li
\cite[Theorem~2.4 and Sections~8.2--8.3]{ABL}.  Their Voronoi formula
is stated for trivial nebentypus.  We first establish the formula for
$\varphi$ and calculate the character factors in its two applications.

\subsection{Voronoi summation and coefficient norms}
Suppose that $N\mid q$ and $(a,q)=1$.  Choose integers $b,d$ with
$ad-bq=1$.  Applying the modular transformation
$\left(\begin{smallmatrix}a&b\\q&d\end{smallmatrix}\right)$ to
$-d/q+i/(q^2y)$ gives
\begin{equation}\label{eq:weight-one-transform}
 \varphi(a/q+iy)
 =\psi(d)\frac{i}{qy}\,
   \varphi\bigl(-d/q+i/(q^2y)\bigr).
\end{equation}
Here $\psi(d)=\psi(a)$ because $\psi$ is quadratic.  Mellin inversion
of \eqref{eq:weight-one-transform} yields, for
$H\in C_c^\infty((0,\infty))$,
\begin{align}
 \sum_{n\geq1}\lambda_\eta(n)e(an/q)H(n)
 &=\frac{\psi(d)}q\sum_{n\geq1}\lambda_\eta(n)e(-dn/q)
       \mathcal H(n/q^2),\label{eq:weight-one-voronoi}\\
 \mathcal H(y)&=2\pi i\int_0^\infty
              H(x)J_0(4\pi\sqrt{xy})\,dx.\notag
\end{align}
Cuspidality justifies the Mellin integrals at both endpoints.
The formula has a single holomorphic Bessel transform.  The estimates
for this transform follow by the integration-by-parts argument in
\cite[Lemma~7.5]{ABL}, with $J_{k-1}=J_0$.

We also need a coefficient estimate uniform in an additive frequency.
The function $(\operatorname{Im}z)^{1/2}|\varphi(z)|$ is invariant under
$\Gamma_0(N)$ and bounded on a fundamental domain: it is bounded on
the compact part and tends to zero at each cusp.  Thus
\[
 \sup_{z\in\mathbb H}(\operatorname{Im}z)^{1/2}|\varphi(z)|<\infty.
\]
For $T\geq2$, put $y=1/T$ in the Fourier expansion and convolve over
one period with
\[
 D_T(t)=\sum_{1\leq j\leq T}\exp(2\pi j/T)e(jt).
\]
Partial summation of the Dirichlet kernel gives
$\|D_T\|_1\ll\log(2T)$.  The convolution cancels the factors
$\exp(-2\pi n/T)$ for $n\leq T$, and consequently
\begin{equation}\label{eq:wilton-weight-one}
 \sup_{\theta\in\mathbb R}
 \left|\sum_{n\leq T}\lambda_\eta(n)e(n\theta)\right|
 \ll_\eta T^{1/2}\log(2T).
\end{equation}
A smooth dyadic cutoff and a factor $n^{-it}$ may be inserted by partial
summation, at the cost of $O(1+|t|)$ and the cutoff seminorms.
The elementary bound by $\tau$ also gives
\begin{equation}\label{eq:spectral-square-norm}
 \sum_{n\leq T}|\lambda_\eta(n)|^2\ll_\nu T^{1+\nu}.
\end{equation}

For later use, fix coprime $m_3,m_4$, a positive integer $D$, and smooth
cutoffs $w_j$ supported on $k_j\asymp K_j$.  Define
\[
 A_\rho=
 \sum_{\substack{m_4k_2-m_3k_1=\rho\\
                  m_3^2k_1\equiv m_4^2k_2\pmod D}}
 \lambda_\eta(k_1)\lambda_\eta(k_2)
 k_1^{-it_1}k_2^{-it_2}w_1(k_1)w_2(k_2).
\]
Expand the congruence as a normalized average of $D$ additive
characters.  For each character, $A_\rho$ is the coefficient sequence
of a product of two trigonometric polynomials, with frequencies
$-m_3k_1$ and $m_4k_2$.  Parseval, the supremum bound
\eqref{eq:wilton-weight-one} on one factor, and
\eqref{eq:spectral-square-norm} on the other imply
\begin{equation}\label{eq:dual-coefficient-norm}
 \|A\|_2\ll_{\eta,\nu,w_1,w_2}
 (K_1K_2)^{(1+\nu)/2}(1+|t_1|+|t_2|)^2.
\end{equation}
The triangle inequality for the normalized character average introduces
no factor of $D$.

\subsection{The double Voronoi transformation}
We first restrict the small variables to be coprime to $N$.  Let
$m_1,m_2\asymp M$ be distinct squarefree integers, with
$(m_1m_2,N)=1$, and write
\[
 d=(m_1,m_2),\qquad m_1=dm_3,\quad m_2=dm_4,\qquad
 D=(m_1-m_2,d^\infty),\quad F_0=ND^2.
\]
The notation $(v,d^\infty)$ means the largest divisor of $|v|$ all of
whose prime divisors divide $d$.  Squarefreeness gives
\[
 (m_3,m_4)=1,\qquad (D,m_3m_4)=1,\qquad d\mid D,
 \qquad (F_0,m_3m_4)=1.
\]
For a smooth function $g$ supported on $[T,2T]$, consider
\[
 \mathcal T(m_1,m_2)=\sum_n
 \lambda_\eta(m_1n+1)\lambda_\eta(m_2n+1)g(n).
\]
Writing $k_i=m_in+1$ transforms the relation between the two arguments
into
\begin{equation}\label{eq:shifted-linear-relation}
 m_4(k_1-1)=m_3(k_2-1),\qquad k_1\equiv1\pmod d.
\end{equation}
Use the circle moduli
\[
 q\asymp Q,\qquad F_0\mid q,\qquad(q,m_3m_4)=1,
\]
where $Q$ is a sufficiently large fixed power of the parameters.
Their total totient weight is $Q^{2+o(1)}/F_0$, as in the circle
construction of \cite[Section~8.2]{ABL}.  In particular, both $q$ and
$q/d$ are divisible by $N$.

After detecting \eqref{eq:shifted-linear-relation}, the two additive
numerators in the Voronoi transformations are
\[
 a_1=m_4a(1+jq/d),\qquad a_2=-m_3a,
 \qquad (a,q)=1,\quad j\pmod d.
\]
Both are units modulo $q$.  Indeed, $d$ is squarefree and $d^2\mid q$,
so every prime divisor of $q$ also divides $q/d$.  Hence
$1+jq/d$ is a unit modulo $q$.  The additional factor from the two
applications of \eqref{eq:weight-one-voronoi} is
\begin{equation}\label{eq:quadratic-cancellation}
 \psi(a_1)\psi(a_2)
 =\psi(-m_3m_4)\psi(a)^2\psi(1+jq/d)
 =\psi(-m_3m_4).
\end{equation}
This scalar is independent of $a$ and $j$.  In particular, the sign
$\psi(-1)=-1$ is retained by the formula.

Write
\[
 S(b,c;q)=\sum_{a\pmod q}^{*}e\bigl((ba+c\bar a)/q\bigr)
\]
for the ordinary Kloosterman sum.  Summing over $a$ and $j$ now gives,
apart from the scalar in \eqref{eq:quadratic-cancellation}, precisely
\begin{equation}\label{eq:ordinary-kloosterman-kernel}
 S\bigl(m_3-m_4,\overline{m_3m_4}(m_4k_2-m_3k_1);q\bigr)
 \boldsymbol{1}_{m_3^2k_1\equiv m_4^2k_2\pmod D}.
\end{equation}
The factors $q^{-2}$, the normalized circle weight, and the
$d$-congruence average are unchanged.
The terms with $m_4k_2=m_3k_1$ have the Ramanujan sum
$S(m_3-m_4,0;q)$.  Since $m_3\ne m_4$, their total is
$O(Q^{-1})$ times a fixed polynomial in the other parameters, by the
same divisor estimate as in \cite[Section~8.2]{ABL}; the choice of $Q$
makes this negligible.

For the remaining terms put $\rho=m_4k_2-m_3k_1$ and divide the
$\rho$-range into dyadic intervals $|\rho|\asymp R$.  The coefficient
norm is \eqref{eq:dual-coefficient-norm}.  We may therefore apply
\cite[Theorem~2.4]{ABL} to \eqref{eq:ordinary-kloosterman-kernel}, with
its parameters
\[
 (r,s,n,m,M,C,Z)
 =\bigl(m_3m_4,F_0,|m_3-m_4|,\rho,R,Q/F_0,Z_1\bigr).
\]
Here $Z_1$ is the smoothness parameter furnished by the Bessel
transforms.  The coprimality condition $(r,s)=1$ follows from the
identities above.  The dual-length truncations and the condition on
the Bessel scale are those in \cite[Section~8.2]{ABL}, because
\eqref{eq:weight-one-voronoi} has its holomorphic transform with $k=1$.
The Kloosterman estimate includes the exceptional spectrum.  All
dependence on the original level $N$ is absorbed into the fixed-form
constant.

In particular, if $g^{(j)}\ll_j T^{-j}$, the resulting correlation
bound, specialized to the shift $1$, is
\begin{equation}\label{eq:shifted-correlation}
 |\mathcal T(m_1,m_2)|\ll_{\eta,\nu,g}
 (MT)^\nu\left\{
 (MT+1)^{1/2}M^{1/2}\frac{D}{d^{1/2}}
 +(MT+1)^{3/4}\frac{D^{1/4}}{M^{1/4}}
 \right\}.
\end{equation}
The two terms are the two contributions with nonnegative powers of
$Q$ in the calculation on the last page of
\cite[Section~8.2]{ABL}.  The arithmetic factor involving the shift
is $(1,Dm_3m_4)^{1/4}=1$.  Thus the character computation
\eqref{eq:quadratic-cancellation} and the norm estimate
\eqref{eq:dual-coefficient-norm} supply the required changes at weight
one.

\subsection{Bilinear summation}
We complete the proof of Proposition~\ref{prop:bilinear}.
First suppose $m\asymp M$, $n\asymp T$, $(m,N)=1$, and $MT\asymp X$.
Cauchy's inequality in $n$ reduces the square of the bilinear sum to
\[
 T\sum_{m_1,m_2}\alpha_{m_1}\overline{\alpha_{m_2}}
 \sum_n g(n)\lambda_\eta(m_1n+1)\lambda_\eta(m_2n+1),
\]
with a smooth majorant $g$ on a fixed enlargement of the $n$-interval.
The diagonal contributes $\ll_\nu X^\nu TX$.  To see this without
losing a factor $M$, sum first over $k=mn+1$.  Each $k$ has at most
$\tau(k-1)$ representations in the two intervals, and the bound
$|\lambda_\eta(k)|\leq\tau(k)$ gives the assertion.

For the off-diagonal terms, fix $d,D$ as above.  The relation
\[
 m_3\equiv m_4\pmod{D/d},\qquad m_3\ne m_4,
\]
implies that the number of pairs is $\ll M^2/(dD)$; if $D/d$ exceeds
a fixed multiple of $M/d$, there are no such pairs.  Substituting this
count into the first term of \eqref{eq:shifted-correlation} gives
\[
 \ll_\nu X^\nu T X^{1/2}M^{5/2},
\]
since $\sum_{d\leq2M}d^{-3/2}$ is bounded and the number of admissible
$D$ for a fixed squarefree $d$ is absorbed by $X^\nu$.  Explicitly, for
any $v>0$, Rankin's bound gives
\[
 \#\{D\leq4M:\operatorname{rad}(D)\mid d\}
 \leq (4M)^v\prod_{p\mid d}(1-p^{-v})^{-1}
 \ll_v M^v d^v;
\]
one chooses $v$ smaller than the prescribed $\nu$.
For the second term, the same count gives
\[
 \ll_\nu X^\nu T X^{3/4}M^{7/4},
\]
using $D\geq d$ and the convergent sum of $d^{-7/4}$.
These are the arithmetic sums in \cite[Proposition~8.1]{ABL}.
We have therefore obtained
\begin{equation}\label{eq:bilinear-square}
 |B|^2\ll_{\eta,\nu}X^\nu
 \left(TX+TX^{1/2}M^{5/2}+TX^{3/4}M^{7/4}\right).
\end{equation}
When $M\leq X^{1/3}$ the middle term is bounded by the last.
Taking square roots and using $T\asymp X/M$ yields
\[
 |B|\ll_{\eta,\nu}X^\nu
 \left(XM^{-1/2}+X^{7/8}M^{3/8}\right).
\]
For $M>X^{1/3}$ the same conclusion follows from the trivial bound
$|B|\ll_\nu X^{1+\nu}$.

A Mellin inversion of $\Phi(mn/X)$ separates the two variables.
On the integration line $\operatorname{Re}s=0$, the resulting factors
$m^{-s}$ and $n^{-s}$ have modulus one; the Mellin transform has rapid
decay.  Dividing $[M_1,M_2]$ into dyadic intervals and summing the two
geometric series proves \eqref{eq:bilinear} under $(m,N)=1$.

Finally, for a squarefree $m$ put
\[
 d_0=(m,\operatorname{rad}(N)),\qquad m=d_0m_0,\qquad n_0=d_0n.
\]
Then $(m_0,N)=1$ and $mn+1=m_0n_0+1$.  For each of the finitely many
$d_0\mid\operatorname{rad}(N)$ use the separate coefficients
\[
 \alpha'_{m_0}=\alpha_{d_0m_0},\qquad
 \beta'_{n_0}=\boldsymbol{1}_{d_0\mid n_0}\beta_{n_0/d_0},
\]
retaining the original interval restrictions in $\alpha'$.
The coprime case applies, and its factors depending on $d_0$ are
absorbed into the constant.  If a lower endpoint becomes less than
one, the corresponding bounded interval is covered by the trivial
bound.  Summing over $d_0$ proves the proposition.

\begin{remark}\label{rem:bilinear-residue-conditions}
An additional bounded function of $m\pmod r$ and $n\pmod r$ can be
inserted in \eqref{eq:bilinear} at a cost of at most $r^2$, by dividing
both coefficient sequences into residue classes.  In particular, a
fixed Dirichlet character $\chi(mn+1)$ costs only a fixed constant.
A restriction on $n$ alone is absorbed directly into $\beta_n$.
\end{remark}

\section{Sampling the Hecke coefficients in progressions}
\label{sec:sampling}

We next combine the shifted bilinear estimate with elementary lattice
counting. The marking primes are smaller than every fixed positive power
of $x$, whereas the primes in $I_x$ are larger than $x^{1-\eps}$.
Consequently every marking weight $H$ satisfies
\begin{equation}\label{eq:mark-removal}
 H(\ell k)=H(k)\qquad(\ell\in I_x).
\end{equation}
In this section $H$ may be one array, a product of two arrays, a constant,
or a fixed linear combination of these. In particular $H$ is bounded,
with a bound depending on the fixed arrays.

\begin{proposition}\label{prop:sampling}
Let $c=\eps/64$ and $R=x^c$. For every fixed Dirichlet character $\chi$
and every $A>0$,
\begin{equation}\label{eq:sampling}
 \sum_{r\leq R}\left|
 \sum_{\substack{u\geq1\\r\mid u+1}}
 \Phi(u/x)H(u)(f_x(u)-C_x)
 \lambda_\eta(u+1)\chi(u+1)\right|\ll_A xL^{-A}.
\end{equation}
\end{proposition}

\subsection{The contribution with a large prime factor}
Expand $f_x$ and write $u=\ell k$. The support of $\Phi$ gives
$x^{\eps/2}\ll k\ll x^\eps$. Divide this range into dyadic intervals
$k\asymp T$, and write uniquely
\[
 k=d^2a,\qquad a\text{ squarefree}.
\]
Put $D=x^{\eps/32}$. For $d\leq D$, set $n=d^2\ell$. By
\eqref{eq:mark-removal} the summand becomes
\[
 H(d^2a)\ind_{d^2\mid n}\ind_{n/d^2\in I_x\ {\rm prime}}
 \Phi(an/x)\lambda_\eta(an+1)\chi(an+1),
 \qquad a\asymp T/d^2.
\]
The congruence $r\mid an+1$ implies $(a,r)=1$ and is the disjoint union
of the conditions
\[
 a\equiv b\pmod r,\qquad n\equiv-b^{-1}\pmod r,
 \qquad b\in(\Z/r\Z)^\times.
\]
There are at most $r$ such pairs. The fixed factor $\chi(an+1)$ is
handled by partitioning $a,n$ into residue classes modulo its fixed
conductor. All restrictions now separate into a bounded coefficient
in $a$ and a bounded coefficient in $n$. No factorization of
$\lambda_\eta(an+1)$ is involved.

Apply Proposition~\ref{prop:bilinear} to each pair, and sum over
$d\leq D$ and $r\leq R$. On a single $T$-interval this gives
\begin{equation}\label{eq:small-squarepart}
 \ll_\nu x^\nu R^2
 \left(xT^{-1/2}D^2+x^{7/8}T^{3/8}D^{1/4}\right).
\end{equation}
The factors in $D$ follow from $\sum_{d\leq D}d\ll D^2$ and
$\sum_{d\leq D}d^{-3/4}\ll D^{1/4}$. The smallest first-variable
scale is $x^{7\eps/16}$ up to a constant, so this application remains
in a positive-power range.

For $d>D$, an absolute bound suffices. Dropping the primality condition
on $\ell$, the number of pairs on one $T$-interval is at most
\[
 \frac{x}{T}\sum_{d>D}\frac{T}{d^2}\ll\frac{x}{D}.
\]
For each pair, the number of $r\leq R$ dividing $\ell k+1$ is at most
$\tau(\ell k+1)$. Thus \eqref{eq:hecke-bounds} and the elementary
divisor bound imply
\begin{equation}\label{eq:large-squarepart}
 \sum_{r\leq R}|\text{contribution with }d>D|
 \ll_{\nu,H}x^{1+2\nu}/D.
\end{equation}
In particular this step costs a divisor factor, rather than $R$.
The three exponents in \eqref{eq:small-squarepart} and
\eqref{eq:large-squarepart}, before logarithmic losses, are at most
\[
 1-\frac\eps4+\frac\eps{16}+\frac\eps{32}+\nu,
 \quad
 \frac78+\frac{3\eps}8+\frac\eps{128}+\frac\eps{32}+\nu,
 \quad
 1-\frac\eps{32}+2\nu.
\]
Choosing $\nu<\eps/512$ and allowing for the $O(L)$ dyadic intervals
gives a total $O(x^{1-\eps/128})$.

\subsection{Cancellation in norm classes}
The term multiplied by $C_x$ is estimated by lattice counting. The ring
$\mathcal O_F$ has class number one and six units. There is a fixed
integer $M_\eta$ such that the function
$\vartheta(z)=\eta((z))$, extended by zero at the conductor, is periodic
modulo $M_\eta\mathcal O_F$. Hence
\begin{equation}\label{eq:lattice-hecke}
 \lambda_\eta(n)=\frac16
 \sum_{\substack{z\in\mathcal O_F\\\Nm z=n}}\vartheta(z).
\end{equation}
The Dirichlet character $\chi(\Nm z)$ is periodic as well.

For every modulus $q$ and every $b\bmod q$, the complete sum of
$\vartheta(z)\chi(\Nm z)$ subject to $\Nm z\equiv b\pmod q$ is zero,
when taken modulo a common multiple of all the fixed moduli and $q$.
To see this, lift a unit $z_0$ on which $\vartheta$ is nontrivial to the
larger finite ring. Such a lift exists by surjectivity of reduction on
the unit groups of these quotient rings. Then
\[
 v=z_0/\overline{z_0},\qquad
 \Nm v=1,\qquad
 \vartheta(v)=\vartheta(z_0)^2\ne1.
\]
Multiplication by $v$ preserves every norm condition and every conductor
exclusion, and multiplies the sum by $\vartheta(v)$. This argument also
applies when $b$ is not a unit modulo $q$.

Tile the Eisenstein lattice by complete residue cells of side $O(q)$.
The radial smooth function in \eqref{eq:lattice-hecke} is supported in a
disk of radius $O(\sqrt x)$ and changes by $O(q/\sqrt x)$ across a cell.
Subtracting its value at one point of each complete cell, and bounding
the boundary cells directly, gives
\begin{equation}\label{eq:norm-progression}
 \left|\sum_{n\equiv b\, (q)}
 \lambda_\eta(n)\chi(n)\Phi((n-1)/x)\right|
 \ll_{\eta,\chi,\Phi}q\sqrt x+q^2.
\end{equation}

\subsection{A square-mean truncation of the marking weights}
We record the truncation estimate that also enters the positive sieve.

\begin{lemma}\label{lem:array-truncation}
Let $H$ be as above, and let $h_0=\lfloor L^{1/100}\rfloor$.
There is a divisor polynomial
\[
 H_0(u)=\sum_d c_d\ind_{d\mid u},\qquad
 \max_{c_d\ne0}d=x^{o(1)},\qquad\sum_d|c_d|=x^{o(1)},
\]
with squarefree support, and a nonnegative function $E_H$ such that
$|H-H_0|\leq E_H$ and
\begin{equation}\label{eq:array-truncation}
 \sum_{u\asymp x}E_H(u)^2
 \ll_H xh_0^{O_H(1)}\frac{C_H^{h_0}}{h_0!}+x^{o(1)}.
\end{equation}
\end{lemma}

\begin{proof}
Expand each array by choosing its represented prime in each interval and
then expanding the remaining damping factors in the divisibility
indicators. If several arrays occur, group equal chosen primes first;
the resulting monomials are indexed by the union of their prime labels.
Truncate the expansion of the unrepresented factors at degree $h_0$.
The Bonferroni inequalities bound the absolute error by a fixed power
of $1+\Omega_0$, times a constant multiple of
$\binom{\Omega_0}{h_0}$; here $\Omega_0$ counts the distinct prime hits in
the union of the fixed marking intervals. This is the represented-label
expansion used in~\cite[proof of Lemma~7.2]{PD}.

For completeness, its square has the required small mean. Let $V_0$ be
the bounded sum of reciprocal primes in those intervals. In the
independent divisor model, group the two $h_0$-element label sets by the
size $j$ of their intersection. Their total expectation is at most
\[
 \sum_{j=0}^{h_0}
 \frac{V_0^{2h_0-j}}{j!(h_0-j)!^2}
 \leq\frac{[2\max(V_0,V_0^2)]^{h_0}}{h_0!}.
\]
The fixed powers coming from represented labels introduce only
$h_0^{O_H(1)}$ and a fixed exponential factor. Every union of labels
in this calculation has degree at most $2h_0+O_H(1)$ and hence product
$x^{o(1)}$. Counting its divisibility condition by $O(x/d)+O(1)$
proves~\eqref{eq:array-truncation}. The total number and coefficient
mass of the retained terms and of these error terms are $x^{o(1)}$,
which also bounds the sum of rounding errors.
\end{proof}

Apply this lemma to the contribution in Proposition~\ref{prop:sampling}
without $f_x$. Its summed truncation error is at most a constant times
\[
 \sum_{u\asymp x}\tau(u+1)|\lambda_\eta(u+1)|E_H(u).
\]
Cauchy's inequality, \eqref{eq:hecke-bounds}, and
$\sum_{n\asymp x}\tau(n)^4\ll xL^{15}$ show that this is $O_A(xL^{-A})$
for every $A$. For a retained $d$, the conditions $d\mid u$ and
$r\mid u+1$ either are inconsistent or specify one residue class for
$n=u+1$ modulo $rd$. Equation~\eqref{eq:norm-progression} and the
coefficient-mass bound therefore give
\[
 x^{1/2+2c+o(1)}+x^{3c+o(1)}
\]
after summing $r\leq R$. This is a power saving. Combining it with the
large-prime-factor estimate proves Proposition~\ref{prop:sampling}.

\section{A divisor-weighted sieve estimate}\label{sec:sieve}

The coefficients $\lambda_\eta(n)$ are bounded by $\tau(n)$, but need not
be bounded independently of $n$.  We therefore estimate the error of the
upper sieve with the divisor weight still present.  The normalization by
$m_W$ will allow us subsequently to remove the marking array.

\subsection{The sieve polynomials}
Put $z=x^\gamma$, where $\gamma>0$ is fixed, and let $h$ be an even
positive integer.  Partition the primes at most $z$ into the nonempty
blocks
\[
 \mathcal B_j=\{p:z^{2^{-j-1}}<p\le z^{2^{-j}}\},\qquad j\ge0,
 \qquad h_j=(j+1)h.
\]
For a finite set $A$ of primes, write $p_A=\prod_{p\in A}p$.
Define polynomials in the divisibility indicators by
\[
 U_j(n)=\sum_{a=0}^{h_j}(-1)^a
       \sum_{\substack{A\subseteq\mathcal B_j\\ |A|=a}}
          \mathbf1_{p_A\mid n},\qquad
 E_j(n)=\sum_{\substack{A\subseteq\mathcal B_j\\ |A|=h_j+1}}
          \mathbf1_{p_A\mid n},
\]
and set
\begin{equation}\label{eq:sieve-polynomials}
 U_h=\prod_jU_j,\qquad
 E_h=\sum_jE_j\prod_{k\ne j}U_k,\qquad V_h=U_h-E_h.
\end{equation}
These are the block polynomials of \cite[Lemma~2.9]{S}.  Their pointwise
properties follow directly from the binomial identity
\[
 \sum_{a=0}^{h_j}(-1)^a\binom ta
 =\begin{cases}1,&t=0,\\ \binom{t-1}{h_j},&t\ge1.
 \end{cases}
\]
In fact, if $I_j(n)$ is the indicator that no prime of $\mathcal B_j$
divides $n$, then $U_j\ge I_j\ge0$ and $U_j-I_j\le E_j$.
Telescoping the product gives
\begin{equation}\label{eq:sieve-pointwise}
 0\le U_h(n)-\mathbf1_{P^-(n)>z}\le E_h(n),\qquad E_h(n)\ge0.
\end{equation}
Here $P^-(n)$ denotes the least prime factor of $n$, with $P^-(1)=\infty$.

Every polynomial in \eqref{eq:sieve-polynomials} is a sum of squarefree
divisor indicators with coefficients of absolute value at most one.
Indeed, the correction indexed by $j$ has degree exactly $h_j+1$ in
block $j$ and degree at most $h_k$ in every other block.  Thus the
correction supports are pairwise disjoint and are disjoint from the
support of $U_h$.  Since
\[
 \sum_{j\ge0}h_j2^{-j}=4h,
\]
all the divisors that occur are at most $z^{4h+2}$.  In particular, writing
\begin{equation}\label{eq:sieve-divisors}
 E_h(n)=\sum_{r\mid n}e_r,
 \qquad |e_r|\le1,
 \qquad e_r=0\quad\hbox{unless $r$ is squarefree and $r\le z^{4h+2}$},
\end{equation}
we have $E_h(n)\le\tau(n)$.

\begin{proposition}[Divisor-weighted upper-sieve error]\label{prop:envelope}
Let $\Phi\ge0$ be smooth with compact support in $(0,\infty)$, and let
$W$ be a fixed marking array with independent-model mean $m_W$.
Fix $c<1/4$, and suppose that $\gamma(4h+2)\le c$.
For all sufficiently large even $h$,
\begin{equation}\label{eq:envelope-bound}
 \limsup_{x\to\infty}\frac{\log x}{x m_W}
 \sum_n\Phi\!\left(\frac{n-1}{x}\right)
       W(n-1)\tau(n)E_h(n)
 \ll_\Phi \frac{e^{-h}}{\gamma^2}.
\end{equation}
The implied constant is independent of the number and locations of the
fixed marking bands.  Error terms tending to zero with $x$ may depend
on these bands, on $h$, and on $\gamma$.
\end{proposition}

\begin{proof}
We first bound the expectation of $E_h$ for the local densities imposed
by the divisor function.  For $s$ near $1$, let
\[
 g_s(p)=2p^{-s}-p^{-2s},\qquad
 \mathcal M_h(s)=\sum_r e_rg_s(r),\qquad
 P_2(z)=\prod_{p\le z}(1-p^{-1})^2,
\]
where $g_s$ is extended multiplicatively to squarefree integers.
For block $j$, let
\[
 A_j(s)=\prod_{p\in\mathcal B_j}(1-g_s(p)),
\]
and let $u_j(s)$ and $e_j(s)$ be the elementary-symmetric expressions
obtained from $U_j$ and $E_j$ by replacing $\mathbf1_{p\mid n}$ by
$g_s(p)$.  The exact identity \eqref{eq:sieve-polynomials} becomes
\begin{equation}\label{eq:block-expectation}
 \mathcal M_h(s)=\sum_j e_j(s)\prod_{k\ne j}u_k(s).
\end{equation}
Choose a sufficiently small absolute $b>0$.  Uniformly on
$|s-1|\le b/\log z$, we have
\[
 |g_s(p)|\ll p^{-1},\qquad
 |g_s(p)-g_1(p)|\ll \frac{b\log p}{p\log z}.
\]
The reciprocal prime mass of each block is bounded by an absolute
constant.  Also $1-g_1(p)=(1-p^{-1})^2\ge1/4$.  Taking logarithms
therefore shows that
\[
 \left|\frac{A_j(s)}{A_j(1)}\right|,
 \left|\frac{A_j(1)}{A_j(s)}\right|
 \le \exp(Cb2^{-j}).
\]
Each $|A_j(s)|$ is bounded below by a positive absolute constant, and
$\prod_j|A_j(s)|\ll P_2(z)$.  On the other hand,
\[
 |e_j(s)|\le\frac{C^{h_j+1}}{(h_j+1)!},\qquad
 |u_j(s)-A_j(s)|\le\sum_{a>h_j}\frac{C^a}{a!}.
\]
The factorial tails, summed over $h_j=(j+1)h$, are $O(e^{-h})$ once
$h$ exceeds an absolute constant.  Substitution into
\eqref{eq:block-expectation}, followed by Cauchy's estimate on a smaller
disk, yields
\begin{equation}\label{eq:sieve-model-bounds}
 |\mathcal M_h(1)|\ll e^{-h}P_2(z),\qquad
 |\mathcal M_h'(1)|\ll (\log z)e^{-h}P_2(z).
\end{equation}
The same argument gives
$\sup_{|s-1|\le b/\log z}|\mathcal M_h(s)|\ll e^{-h}P_2(z)$.
It applies to complex $s$ because it uses the polynomial identity and
absolute elementary-symmetric bounds.

Next fix squarefree integers $d,r$ with $(d,r)=1$.  Orthogonality of
Dirichlet characters gives, initially for $\Re s>1$,
\begin{align}
 &\sum_{\substack{n\ge1\\r\mid n\\n\equiv1\pmod d}}
             \frac{\tau(n)}{n^s}\notag\\
 &\qquad=
 \frac{r^{-s}}{\varphi(d)}
   \sum_{\vartheta\bmod d}\vartheta(r)L(s,\vartheta)^2
                 \prod_{p\mid r}(2-\vartheta(p)p^{-s}).
 \label{eq:divisor-progression-series}
\end{align}
To check the factor at $p\mid r$, use
$\sum_{a\ge0}\tau(p^{a+1})t^a=(2-t)/(1-t)^2$.
If $(d,r)>1$, the original divisibility conditions are incompatible.
The principal-character term of \eqref{eq:divisor-progression-series}
is exactly
\begin{equation}\label{eq:principal-pole-factor}
 \zeta(s)^2g_s(r)h_s(d),\qquad
 h_s(d)=\prod_{p\mid d}\frac{(1-p^{-s})^2}{p-1}.
\end{equation}
In particular,
\begin{equation}\label{eq:mark-divisor-density}
 h_1(p)=\frac1p-\frac1{p^2}.
\end{equation}

Write $\Phi_x(t)=\Phi(t-x^{-1})$, so that
$\Phi_x(n/x)=\Phi((n-1)/x)$.  Its smooth seminorms are bounded uniformly
for large $x$.  Put
$\widehat\Phi_x(s)=\int_0^\infty\Phi_x(t)t^{s-1}\,dt$.
Mellin inversion in
\eqref{eq:divisor-progression-series}, followed by a shift to
$\Re s=3/4$, crosses only the double pole of the principal term at $1$.
The standard polynomial bounds for Dirichlet $L$-functions on this
fixed strip and the rapid decay of $\widehat\Phi_x$ bound the remaining
integral by
\begin{equation}\label{eq:divisor-contour-error}
 O_\Phi\!\left(x^{3/4}d^{C}3^{\omega(r)}r^{-3/4}\right)
\end{equation}
for an absolute fixed $C$.

Apply Lemma~\ref{lem:array-truncation} to write
\[
 W_0(u)=\sum_d c_d\mathbf1_{d\mid u},\qquad
 |W(u)-W_0(u)|\le E_{\mathrm{arr}}(u),\qquad
 \max d=x^{o(1)},\quad \sum_d|c_d|=x^{o(1)}.
\]
All these $d$ are squarefree.  With
$h_0=\lfloor(\log x)^{0.01}\rfloor$, the second-moment bound in that
lemma is
\[
 \sum_{u\asymp x}E_{\mathrm{arr}}(u)^2
 \ll x h_0^{O_W(1)}\frac{C_W^{h_0}}{h_0!}+x^{o(1)}.
\]
Since $0\le E_h(n)\le\tau(n)$, Cauchy's inequality and
$\sum_{n\asymp x}\tau(n)^4\ll x(\log x)^{15}$ show that replacing
$W$ by $W_0$ in the sum of the proposition costs
\begin{equation}\label{eq:sieve-array-error}
 \ll_\Phi\sum_{n\asymp x}\tau(n)^2E_{\mathrm{arr}}(n-1)
 \ll_{A,W}x(\log x)^{-A}
\end{equation}
for every fixed $A>0$.  This estimate treats the whole polynomial $E_h$
at once.

The contour errors \eqref{eq:divisor-contour-error}, summed over
$r\le x^c$ and the retained $d$, are
$O(x^{3/4+c/4+o(1)})$.  It remains to compute the sum of the pole
contributions.  Their holomorphic factor is
\begin{equation}\label{eq:joint-pole}
 \mathcal J_h(s)=\sum_r e_rg_s(r)
                     \sum_{\substack{d\\(d,r)=1}}c_dh_s(d).
\end{equation}
We claim that, uniformly for $|s-1|\le b/\log z$,
\begin{equation}\label{eq:joint-pole-mean}
 \mathcal J_h(s)=m_W\mathcal M_h(s)+O_{A,W,h,\gamma}((\log x)^{-A})
\end{equation}
for every fixed $A$.

Indeed, at a marking prime $p$,
$h_s(p)=p^{-1}+O(p^{-2})$ on this disk.  The polynomial expectation
of the fixed array at these parameters consequently differs from its
independent-model mean by
$O_W(\sum_{p\text{ marking}}p^{-2})$.
This follows either by changing one local factor at a time in its
absolutely convergent divisor expansion, or by the corresponding
finite polynomial identity for the truncated array.  Excluding a
marking prime that divides $r$ changes the expectation by at most
\[
 O_W\!\left(\sum_{\substack{p\mid r\\p\text{ marking}}}\frac1p\right)
 \ll_W (\log x)\exp\!\bigl(- (\log x)^{0.1}\bigr).
\]
Both errors decrease faster than every negative power of $\log x$.
The model truncation has the same factorial tail as the physical
truncation.  Finally,
\[
 \sum_r|e_rg_s(r)|\le\prod_{p\le z}(1+|g_s(p)|)
                  \ll (\log z)^C.
\]
Multiplying the preceding errors by this bound proves
\eqref{eq:joint-pole-mean}.  The argument is valid for complex local
parameters by the same absolute polynomial estimates.  Cauchy's
estimate gives its differentiated version at $s=1$, losing only a
factor $\log z$.

The required residue is now that of
$x^s\widehat\Phi_x(s)\zeta(s)^2\mathcal J_h(s)$ at $s=1$.
Writing $\gamma_E$ for Euler's constant, it equals
\begin{align}
 x m_W\bigl\{&[(\log x)\widehat\Phi_x(1)+\widehat\Phi_x'(1)
                    +2\gamma_E\widehat\Phi_x(1)]\mathcal M_h(1)
 \notag\\
 &\hspace{25mm}+\widehat\Phi_x(1)\mathcal M_h'(1)\bigr\}
       +O_{A,W,h,\gamma}(x(\log x)^{-A}).
 \label{eq:divisor-residue}
\end{align}
Mertens' estimate gives $P_2(z)\ll(\log z)^{-2}$.
Using \eqref{eq:sieve-model-bounds}, $\log z=\gamma\log x$, the contour
error, and \eqref{eq:sieve-array-error}, we conclude that
\[
 \sum_n\Phi\!\left(\frac{n-1}{x}\right)W(n-1)\tau(n)E_h(n)
 \ll_\Phi\frac{x m_We^{-h}}{\gamma^2\log x}
              +o_{W,h,\gamma}(x/\log x).
\]
Here $\gamma<1/4$, so the derivative term, which costs
$1/\gamma$ after normalization, is covered by $1/\gamma^2$.
For fixed $W$, its mean is bounded away from zero; dividing and taking
the limit proves the proposition, with the stated uniformity.
\end{proof}

\begin{corollary}[The marked rough sum]\label{cor:rough-sum}
Fix the giant-factor interval and $\eps$ as above, and put $c=\eps/64$.
For each sufficiently large even $h$, set
$\gamma=c/(4h+3)$.  For every fixed marking array $W$,
\begin{equation}\label{eq:presieve}
 \limsup_{x\to\infty}\frac{\log x}{x m_W}
 \left|\sum_{P^-(n)>x^\gamma}
  \Phi\!\left(\frac{n-1}{x}\right)W(n-1)
  (f_x(n-1)-C_x)\lambda_\eta(n)\chi(n)\right|
 \ll_{\Phi,\eps}\frac{e^{-h}}{\gamma^2}.
\end{equation}
The surviving constant is independent of the marking bands.
\end{corollary}

\begin{proof}
The upper polynomial $U_h(n)$ has divisor coefficients of absolute
value at most one and level
$z^{4h+2}\le x^c$.  Proposition~\ref{prop:sampling} therefore gives
\[
 \sum_n\Phi\!\left(\frac{n-1}{x}\right)W(n-1)
       (f_x(n-1)-C_x)\lambda_\eta(n)\chi(n)U_h(n)
       =o(x/\log x).
\]
On the support of $\Phi$, the centered statistic $f_x-C_x$ is bounded
by a constant depending only on $\eps$.  The absolute error in replacing
$U_h$ by $\mathbf1_{P^-(n)>z}$ is bounded by that constant times the
sum in Proposition~\ref{prop:envelope}, because
$|\lambda_\eta(n)\chi(n)|\le\tau(n)$ and
\eqref{eq:sieve-pointwise} holds.  This proves \eqref{eq:presieve}.
\end{proof}

\section{Extraction of the prime trace}\label{sec:extraction}

We next remove composites from the rough sum.  The prime coefficient
has zero mean in every Dirichlet test by Lemma~\ref{lem:prime-tests}.
Consequently the marked bilinear estimate removes the composite terms
directly.

\begin{proposition}[Prime extraction]\label{prop:extraction}
Let $0<\gamma<1/2$ be fixed, and put
$a(n)=\lambda_\eta(n)\chi(n)$.  Let $G_x$ be bounded uniformly on the
support of $\Phi(u/x)$ and invariant under multiplication by every
marking prime.  For a marking array $W$ with sufficiently many bands,
\begin{align}
 &\sum_{p\ \mathrm{prime}}\Phi\!\left(\frac{p-1}{x}\right)
                  W(p-1)G_x(p-1)a(p)\notag\\
 &\qquad=
 \sum_{P^-(n)>x^\gamma}\Phi\!\left(\frac{n-1}{x}\right)
                  W(n-1)G_x(n-1)a(n)+o(x/\log x).
 \label{eq:prime-extraction}
\end{align}
The required number of bands is independent of their fixed exponents.
In particular this holds for $G_x=f_x-C_x$.
\end{proposition}

\begin{proof}
Write $z=x^\gamma$ and $J=\lceil2/\gamma\rceil$.
For all sufficiently large $x$, a $z$-rough integer on the support has
at most $J$ prime factors counted with multiplicity.  Hence
$|a(n)|\le\tau(n)\le2^J$ there.  The number of such integers divisible
by the square of a prime greater than $z$ is at most
\[
 Cx\sum_{q>z}q^{-2}\ll x/z.
\]
The array and $G_x$ are bounded for fixed parameters, so these integers
contribute $O_{\gamma,W}(x^{1-\gamma})=o(x/\log x)$.

A remaining composite can be written as a product of $j$ distinct
primes, $n=p_1\cdots p_j$, with $2\le j\le J$.  Summation over ordered
factorizations, with weight $1/j!$, counts it once.  Coprime
multiplicativity gives
$a(n)=\prod_{i=1}^ja(p_i)$.  Isolate $m=p_1$ and write
$v=p_2\cdots p_j$.  The coefficient of $v$ is
\[
 \beta_j(v)=
 \sum_{\substack{p_2\cdots p_j=v\\p_i>z}}
                         \prod_{i=2}^ja(p_i),
 \qquad |\beta_j(v)|\le 2^{j-1}(j-1)!.
\]
We may temporarily allow repeated primes in this expression: their
contribution is bounded by the preceding square-divisibility estimate,
since both the original weights and the ordered-product weights are
bounded in terms of $\gamma$.  The coefficient $\beta_j$ is supported
on $z$-rough integers and is bounded independently of $x$.

Decompose $m$ and $v$ into dyadic intervals.  Both variables are at least
$x^\gamma$, their product is comparable with $x$, and there are
$O((\log x)^2)$ relevant boxes.  Replacing
$\Phi((mv-1)/x)$ by $\Phi(mv/x)$ costs only a fixed power of $\log x$:
the pointwise change is $O_\Phi(x^{-1})$ and the relevant divisor moments
have size $x$ times a fixed logarithmic power.  Mellin inversion then
separates the product cutoff.  Its rapidly decaying transform permits
restriction to $|t|\le(\log x)^B$, with arbitrarily small logarithmic
error after choosing $B$.

The first coefficient in a separated box is
$\mathbf1_{m\text{ prime}}a(m)m^{it}$.
Lemma~\ref{lem:prime-tests} verifies all its Dirichlet tests, including
the extra logarithmic frequency $t$.  Proposition~\ref{prop:transfer}
therefore applies with second coefficient $\beta_j(v)v^{it}$ and core
$G_x(mv-1)$.  A bounded clipping and rescaling of $G_x$, if necessary,
make it globally bounded without changing it on the support.  This
preserves its marking-prime invariance.  For $G_x=f_x-C_x$, that
invariance is exact because no marking prime belongs to the giant
interval.

Every such box is $O_A(x(\log x)^{-A})$ for an arbitrarily prescribed
fixed $A$, once sufficiently many bands have been chosen.  Choose $A$
to absorb the dyadic decomposition and Mellin truncation.  Summing over
$j$ proves that the composite contribution is $o(x/\log x)$.
All primes on the support exceed $z$ for large $x$, so their contribution
to the rough sum is precisely the left side of
\eqref{eq:prime-extraction}.
\end{proof}

\begin{theorem}[Cubic traces and a large prime factor]\label{thm:trace}
Let $\eta$ be a fixed nontrivial cubic Hecke character of
$F=\Q(\zeta_3)$ satisfying $\eta^\sigma=\eta^{-1}$, and let $\chi$ be
any fixed Dirichlet character.  For the giant-factor statistic $f_x$,
\begin{equation}\label{eq:trace-centered}
 \sum_{p\ \mathrm{prime}}\Phi\!\left(\frac{p-1}{x}\right)
    \chi(p)t_\eta(p)(f_x(p-1)-C_x)=o(x/\log x).
\end{equation}
Consequently,
\begin{equation}\label{eq:trace-uncentered}
 \sum_{p\ \mathrm{prime}}\Phi\!\left(\frac{p-1}{x}\right)
                    \chi(p)t_\eta(p)f_x(p-1)=o(x/\log x).
\end{equation}
\end{theorem}

\begin{proof}
We prove the assertion for nonnegative $\Phi$; decomposition into a
fixed linear combination of such test functions gives the general
smooth version if required.  Fix a sufficiently large even $h$, set
$c=\eps/64$ and $\gamma=c/(4h+3)$, and choose a sufficient number $K$
of bands for Proposition~\ref{prop:extraction}.  Corollary~\ref{cor:rough-sum}
and that proposition imply, for every fixed array of this size,
\[
 \limsup_{x\to\infty}\frac{\log x}{x m_W}
 \left|\sum_p\Phi\!\left(\frac{p-1}{x}\right)W(p-1)
           (f_x(p-1)-C_x)a(p)\right|
 \ll_{\Phi,\eps}\frac{e^{-h}}{\gamma^2}.
\]

For an arbitrary fixed positive integer $B$, choose $B$ disjoint arrays
$W_1,\ldots,W_B$ of size $K$, with means $m_1,\ldots,m_B$, and write
\[
 A_B(u)=\frac1B\sum_{b=1}^B\frac{W_b(u)}{m_b},\qquad
 Z_B(u)=|A_B(u)-1|^2.
\]
The positive prime variance estimate \eqref{eq:array-variance}, proved
in \cite[Section~7]{PD}, gives
\[
 \limsup_{x\to\infty}\frac{\log x}{x}
       \sum_p\Phi\!\left(\frac{p-1}{x}\right)Z_B(p-1)
       \ll_\Phi \frac{C_K}{B}.
\]
At primes $|a(p)|\le2$ and $f_x(p-1)-C_x$ is uniformly bounded on the
support.  Cauchy's inequality and the usual upper bound for the number
of primes thus give
\begin{align*}
 &\left|\sum_p\Phi\!\left(\frac{p-1}{x}\right)
        (A_B(p-1)-1)(f_x(p-1)-C_x)a(p)\right|\\
 &\qquad\ll_{\Phi,\eps}
 \left(\sum_p\Phi\!\left(\frac{p-1}{x}\right)Z_B(p-1)\right)^{1/2}
 \left(\sum_p\Phi\!\left(\frac{p-1}{x}\right)\right)^{1/2}.
\end{align*}
Average the marked bounds over $b$ and take $x\to\infty$ with all
these choices fixed.  The result is
\[
 \limsup_{x\to\infty}\frac{\log x}{x}
 \left|\sum_p\Phi\!\left(\frac{p-1}{x}\right)
            (f_x(p-1)-C_x)a(p)\right|
 \ll_{\Phi,\eps}\frac{e^{-h}}{\gamma^2}
                  +O_{\Phi,\eps}\!\left(\sqrt{\frac{C_K}{B}}\right).
\]
First let $B$ become arbitrarily large with $h$ and $K$ fixed.
Then let $h$ tend to infinity.  Since
$\gamma^{-2}=(4h+3)^2/c^2$, the remaining bound tends to zero.
At each stage only finitely many arrays are used before taking the
limit in $x$.  This proves \eqref{eq:trace-centered}, since
$a(p)=\chi(p)t_\eta(p)$ away from finitely many primes.

Finally Lemma~\ref{lem:prime-tests}, with the fixed smooth cutoff,
gives
$\sum_p\Phi((p-1)/x)\chi(p)t_\eta(p)=o(x/\log x)$.
As $C_x$ is bounded, subtracting this term from
\eqref{eq:trace-centered} proves \eqref{eq:trace-uncentered}.
\end{proof}

\section{Cubic Frobenius conditions}
\label{sec:frobenius}

We deduce Theorem~\ref{thm:reservoir} from the arithmetic progression
law and the cubic trace estimate. Let
$K=F(b_1^{1/3},\ldots,b_s^{1/3})$ and $H=\Gal(K/F)$ as in that theorem.
Kummer theory identifies $H$ with an elementary abelian $3$-group.
Complex conjugation fixes the real cube roots and inverts $\zeta_3$;
therefore
\[
 \Gal(K/\Q)=H\rtimes\langle\sigma\rangle,\qquad
 \sigma h\sigma^{-1}=h^{-1}.
\]
The commutators with $\sigma$ generate $H$, since $h^{-2}=h$ in a
group of exponent three. If $H\ne1$, the maximal abelian subextension
of $K/\Q$ is consequently $F$. In particular,
\begin{equation}\label{eq:intersection}
 K\cap\Q(\zeta_M)=F\qquad(3\mid M).
\end{equation}
For $H=1$ this is immediate as well.

Every nontrivial character $\eta\in\widehat H$ is, by class field
theory, a cubic Hecke character of $F$ with $\eta^\sigma=\eta^{-1}$.
Let $\mathcal R$ contain one character from each pair
$\{\eta,\eta^{-1}\}$ of nontrivial characters. Finite Fourier inversion
on $H$ gives, for an inversion-stable $\mathcal C$,
\begin{equation}\label{eq:finite-fourier}
 \ind_{\mathcal C}(h)=\frac{|\mathcal C|}{|H|}
 +\sum_{\eta\in\mathcal R}c_\eta
       \bigl(\eta(h)+\eta(h)^{-1}\bigr),\qquad
 c_\eta=\frac1{|H|}\sum_{g\in\mathcal C}\overline{\eta(g)}.
\end{equation}
The coefficients $c_\eta$ are real because $\mathcal C$ is
inversion-stable. At an unramified split rational prime the paired
character value is exactly $t_\eta(p)$.

Expand the fixed residue-class indicator as
\begin{equation}\label{eq:dirichlet-expand}
 \ind_{p\bmod M\in U}
 =\sum_{\chi\bmod M}b_\chi\chi(p),\qquad
 b_\chi=\frac1{\varphi(M)}\sum_{u\in U}\overline{\chi(u)}.
\end{equation}
This identity retains the zero extension on nonunits. Inserting
\eqref{eq:finite-fourier} and \eqref{eq:dirichlet-expand},
Theorem~\ref{thm:trace} makes every nonconstant term $o(x/L)$.
Proposition~\ref{prop:progressions}, the prime number theorem in fixed
progressions, and \eqref{eq:c-eps} evaluate the constant term as
\[
 \left(\frac{|U|}{\varphi(M)}\frac{|\mathcal C|}{|H|}
 c_\eps\int\Phi+o(1)\right)\frac{x}{L}.
\]
This proves Theorem~\ref{thm:reservoir}. Relation~\eqref{eq:intersection}
also shows directly why no further compatibility factor occurs between
the rational congruence and the cubic condition.

\section{The finite obstructions and the final sieve}
\label{sec:final}

\subsection{Choosing the quadratic progression}
We give the elementary choice of progression explicitly; it is the
quadratic reciprocity argument of~\cite[Lemma~1]{AnwarPappalardi}.
Let $V$ be the $\F_2$-subspace of $\Q^\times/\Q^{\times2}$ generated
by the classes of the $a_i$. Failure of \textup{(A)} is equivalent to
the existence of a linear functional $\ell:V\to\F_2$ such that
\[
 \ell([a_i])=1\qquad(1\leq i\leq r).
\]
Indeed, the only obstruction to specifying these values is a relation
among an odd number of the $[a_i]$.

Enlarge $V$ by adjoining $[-1],[2],[3]$ and the classes of the primes
dividing $a_1\cdots a_r$, and extend $\ell$ to this space. If possible,
choose such an extension with $\ell([-3])=1$. If this is impossible,
$[-3]$ belongs to $V$ and every admissible functional takes the value
zero on it. Expressing $[-3]$ as a sum of classes $[a_i]$ shows that
it is the product of an even number of the $a_i$ modulo squares.

Let $\mathcal T$ consist of $3$ and the odd prime divisors of the bases,
and put
\[
 M_0=8\prod_{q\in\mathcal T}q.
\]
Choose a unit class modulo $8$ with the prescribed Legendre values for
$-1$ and $2$. For each $q\in\mathcal T$, quadratic reciprocity prescribes
one of the two possible Legendre values of $u\bmod q$ in order to have
$({q}/{p})=(-1)^{\ell([q])}$. When $q>3$, either choice has
$(q-1)/2\geq2$ representatives, so we may also require $u\not\equiv1$
modulo $q$. At $q=3$ there is a unique choice for the prescribed sign.
The Chinese remainder theorem gives $u_0\in(\Z/M_0\Z)^\times$ such that
every prime $p\equiv u_0\pmod{M_0}$ satisfies
\begin{equation}\label{eq:quadratic-choice}
 \left(\frac{a_i}{p}\right)=-1\quad(1\leq i\leq r),
 \qquad p\not\equiv1\pmod q\quad(q\in\mathcal T,\ q>3).
\end{equation}
Moreover $p\equiv2\pmod3$ if $\ell([-3])=1$, and $p\equiv1\pmod3$
otherwise, because $({-3}/{p})$ is the quadratic character modulo $3$.

In the first case no cubic condition is needed. In the second case,
failure of \textup{(B)} supplies a prime $\ell_0\equiv1\pmod3$ for
which none of the $a_i$ is a cube. This prime divides none of the bases,
since zero is a cube. Its Frobenius in
\[
 K=F(a_1^{1/3},\ldots,a_r^{1/3})
\]
shows that the set
\begin{equation}\label{eq:good-cubic-set}
 \mathcal C=
 \{h\in\Gal(K/F):h(a_i^{1/3})\ne a_i^{1/3}
       \text{ for all }i\}
\end{equation}
is nonempty. It is inversion-stable. At a split unramified prime its
Frobenius condition says that every $a_i$ is a noncube. In this case put
$d_{\mathcal C}=|\mathcal C|/|H|>0$; in the case with no cubic condition
put $d_{\mathcal C}=1$.

\subsection{The uniform splitting estimate}
For $p\nmid a$ write
\[
 i_p(a)=\frac{p-1}{\ord_p(a)}.
\]
For a prime $q$ and $p\nmid aq$, the condition $q\mid i_p(a)$ is
equivalent to complete splitting in $\Q(\zeta_q,a^{1/q})$.
The field-degree and smooth prime-ideal estimates in
\cite[Lemmas~9.1--9.2]{AR}, as combined before the restricted-range
specialization in the proof of its Proposition~2.2, give the following
form. There is a common $\delta_0=10^{-6}$ such that, for every fixed
$a\in\Z\setminus\{0,1,-1\}$ and every sufficiently large prime $q$
(depending only on $a$),
\begin{equation}\label{eq:splitting}
 \#\{x<p\leq2x:q\mid i_p(a)\}
 \ll_a\frac{x}{q(q-1)\log x}
       +\frac{x^{1-\delta_0}\log(2q)}{\log x}.
\end{equation}
The implied constant is independent of $q$. A fixed smooth majorant
for the interval gives the same upper bound for sharp endpoints.

Choose $0<\eps<\min(\delta_0/4,1/4)$ in \eqref{eq:giant-def}.
Let $Y$ exceed the fixed exceptional primes for each of the finitely
many bases and every prime dividing $M_0$. Enlarge the progression by
putting
\[
 M_Y=M_0\prod_{\substack{3<q\leq Y\\q\nmid M_0}}q,
\]
where here and below $q$ in such products is prime. Let $U_Y$ be all
classes modulo $M_Y$ that equal $u_0$ modulo $M_0$ and avoid $0$ and
$1$ modulo every new $q$. Their relative density among primes is
\begin{equation}\label{eq:density-Y}
 d_Y=\frac{|U_Y|}{\varphi(M_Y)}
 =\frac1{\varphi(M_0)}
  \prod_{\substack{3<q\leq Y\\q\nmid M_0}}\frac{q-2}{q-1}
 \asymp_S\frac1{\log Y}.
\end{equation}
For the last assertion use Mertens' theorem and
\[
 \frac{q-2}{q-1}
 =\left(1-\frac1q\right)
  \left(1-\frac1{(q-1)^2}\right).
\]
The second product converges to a positive limit.

Summing \eqref{eq:splitting} over the bases and over
$Y<q\leq2x^\eps$ yields
\begin{equation}\label{eq:intermediate}
 \#\{x<p\leq2x:\text{some }q\in(Y,2x^\eps]
                \text{ divides some }i_p(a_i)\}
 \leq C_S\frac{x}{Y\log x}+O_S(x^{1-\delta_0+\eps}).
\end{equation}
Here $C_S$ is independent of $Y$. Fix $Y$ large enough that
\[
 C_S/Y<\tfrac14 d_Yd_{\mathcal C}c_\eps\int\Phi.
\]
Such a choice is possible by \eqref{eq:density-Y}. From now on $Y$,
$M_Y$, and $U_Y$ remain fixed.

\subsection{Proof of Theorem~\ref{thm:main}}
Theorem~\ref{thm:reservoir}, with the cubic condition
\eqref{eq:good-cubic-set} when necessary, gives
\begin{equation}\label{eq:positive-reservoir}
 \left(d_Yd_{\mathcal C}c_\eps\int\Phi+o(1)\right)\frac{x}{\log x}
\end{equation}
as the weighted count of suitable primes with
$p-1=kQ$, $Q\in I_x$ prime, and $k<2x^\eps$. Compact support inside
$(1,2)$ ensures that these primes lie in $(x,2x]$ for all sufficiently
large $x$. The weights are at most one.

No prime $q\leq Y$ divides any $i_p(a_i)$: the prime $2$ is excluded
by \eqref{eq:quadratic-choice}; the prime $3$ either does not divide
$p-1$ or is excluded by the noncube condition; every larger such $q$
is excluded by $p\not\equiv1\pmod q$. Equation~\eqref{eq:intermediate}
removes all remaining index primes at most $2x^\eps$, at a cost smaller
than one quarter of the main term in \eqref{eq:positive-reservoir},
up to $o(x/\log x)$.

If an index prime remains, it must be $Q$, since it divides $kQ$ and
is larger than $k$. The condition $Q\mid i_p(a_i)$ implies
$a_i^k\equiv1\pmod p$. Every such $p$ is therefore a divisor of the
nonzero integer
\[
 \mathcal N_x=
 \prod_{i=1}^r\prod_{1\leq j\leq\lfloor2x^\eps\rfloor}|a_i^j-1|.
\]
Since $|a_i|\geq2$,
\[
 \log\mathcal N_x\ll_S\sum_{j\leq2x^\eps}j\ll_S x^{2\eps}.
\]
It follows that at most $O_S(x^{2\eps}/\log x)=o(x/\log x)$ primes
larger than $x$ divide $\mathcal N_x$. Subtracting these losses from
\eqref{eq:positive-reservoir} proves \eqref{eq:main}, for example with
$c_S$ equal to one quarter of its positive leading constant. Applying
the dyadic bound to $(x/2,x]$ and using the prime number theorem gives
the positive lower relative density.

Finally suppose \textup{(A)} holds. At an odd prime where all the bases
are primitive roots, all their Legendre symbols equal $-1$. Their
product over the indicated odd subset is then $-1$, contradicting the
square relation. If \textup{(B)} holds, the even product instead forces
$({-3}/{p})=1$, hence $p\equiv1\pmod3$. The second part of
\textup{(B)} makes at least one base a cube at $p$, so that its order
divides $(p-1)/3$. The finitely many primes dividing the relations or
the bases can be discarded. Thus $\mathcal P_S$ is finite in either
case, completing the proof.\hfill$\square$

\begin{example}
For $S=\{2,-6\}$ the relation $2(-6)=-3\cdot2^2$ forces the split
case, but both bases are primitive roots modulo $13$. The classes of
$2$ and $-6$ are independent in $F^\times/F^{\times3}$: their
valuations at the primes above $2$ and $3$ show this successively.
Hence $H\simeq(\Z/3\Z)^2$, and $\mathcal C$ has four elements.
If $\eta_1,\eta_2$ are the two coordinate characters, then
\[
 \ind_{\mathcal C}
 =\frac{4-2t_{\eta_1}-2t_{\eta_2}
                  +t_{\eta_1\eta_2}+t_{\eta_1\eta_2^{-1}}}{9}
\]
at split primes. This displays explicitly the four nonconstant trace
terms handled by Theorem~\ref{thm:trace}.
\end{example}

\end{document}